\RequirePackage{fix-cm}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}

\usepackage[scaled=.93]{helvet}
\usepackage{microtype}
\usepackage[left=25.5mm,right=25.5mm,top=24.5mm,bottom=24mm,headheight=22pt,headsep=18pt,footskip=31pt]{geometry}
\usepackage{booktabs,array,tabularx,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182638}
\definecolor{blue}{HTML}{165473}
\definecolor{accent}{HTML}{974128}
\definecolor{slate}{HTML}{46596A}
\definecolor{rulecol}{HTML}{ADBBC6}
\definecolor{wash}{HTML}{EEF4F7}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue,
pdftitle={Relational Dynamics and the Emergence of Physical Structure II: From Physical Realization to Gravitational Dynamics},
pdfauthor={Yangcheng Li},
pdfsubject={An exposition of the second edition, with tests for measurement, matter and geometric dynamics},
pdfkeywords={relational dynamics, physical unification, quantum instruments, gauge theory, emergent gravity, constraint closure, locality},
pdfdisplaydoctitle=true,bookmarksopen=true,pdfstartview=FitH}
\newcommand{\site}{https://liyc-math.github.io/unification.html?edition=r000002-748e90a97e21\#edition}
\newcommand{\ed}{https://liyc-math.github.io/unification/r000002-748e90a97e21}
\newcommand{\vol}[3]{\href{\ed/volume-#1.pdf\#page=#2}{#3}}
\newcommand{\va}[2]{\vol{13}{#1}{#2}}
\newcommand{\vb}[2]{\vol{14}{#1}{#2}}
\newcommand{\ov}[1]{\href{\ed/overview.pdf\#page=#1}{O#1}}
\newcommand{\gd}[1]{\href{\ed/guide.pdf\#page=#1}{Guide, p.~#1}}
\newcommand{\old}[2]{\href{https://hexagonmath.org/pdf/2612.06940v1\#page=#1}{#2}}
\makeatletter
\renewcommand{\@biblabel}[1]{\sffamily\bfseries\color{accent}[#1]}
\makeatother
\newcommand{\pg}[2]{\hyperlink{sec-#1}{#2}}
\newcommand{\atp}[1]{\pg{#1}{p.~\pageref*{p-#1}}}
\newcommand{\smalltype}{\sffamily\fontsize{9.4}{11.9}\selectfont}
\newcommand{\caps}[1]{{\sffamily\bfseries\fontsize{9}{11}\selectfont\textls[82]{#1}}}
\newcommand{\head}[3]{\clearpage\pdfbookmark[0]{#2}{#1}\hypertarget{sec-#1}{}\label{p-#1}%
 {\color{accent}\caps{#3}\par}\vspace{2pt}%
 {\color{ink}\fontsize{21.3}{24.7}\selectfont\bfseries #2\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\addvspace{9pt}{\sffamily\bfseries\fontsize{12.9}{15.5}\selectfont\color{blue}#1\par}\nobreak\vspace{-1pt}}
\newcommand{\foot}[1]{\par\vfill\noindent{\color{rulecol}\rule{\linewidth}{.5pt}}\par\nobreak\vspace{-2.8pt}{\smalltype\color{slate}#1\par}}
\newcommand{\key}[1]{\par\addvspace{6pt}\begingroup\setlength{\fboxsep}{9pt}
\noindent\colorbox{wash}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}\fontsize{11.1}{14.5}\selectfont #1}}\par\endgroup\addvspace{6pt}}
\newcommand{\sep}{\enspace{\color{rulecol}\textbar}\enspace}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\st}{\mathsf T}
\newcommand{\Lo}{\mathcal L}
\newcommand{\ii}{\mathrm i}
\newcommand{\smalltab}{\smalltype\renewcommand{\arraystretch}{1.2}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecol}\leaders\hrule height .48pt\hfill}}
\AtBeginDocument{\color{ink}\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}}
\title{Relational Dynamics and the Emergence of Physical Structure II: From Physical Realization to Gravitational Dynamics}
\author{Yangcheng Li}
\date{2 January 2027}
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}
\begin{document}
\pdfbookmark[0]{From physical realization to gravitational dynamics}{start}
{\fontsize{26.1}{29.6}\selectfont\bfseries Relational Dynamics and the\\Emergence of Physical Structure {\color{accent}II}\par}
{\sffamily\bfseries\fontsize{14}{17}\selectfont\color{blue}From Physical Realization to Gravitational Dynamics\par}
\vspace{2pt}
{\sffamily\bfseries\fontsize{12.3}{14.6}\selectfont Yangcheng Li\par}
\vspace{-4.5pt}
{\sffamily\fontsize{10}{12}\selectfont\color{slate}School of Mathematical Sciences, South China Normal University\enspace$\cdot$\enspace\href{mailto:liyc@m.scnu.edu.cn}{liyc@m.scnu.edu.cn}\par}
\vspace{3pt}

\begin{abstract}
Can the same microscopic dynamics account for a measuring device, the matter it observes and the gravitational field that both produce? We review the two new volumes of \emph{Relational Dynamics and the Emergence of Physical Structure} and derive two quantitative tests. Devices that agree on every uninterrupted trial can disagree after feedback. In one scaling limit, fifteen lattice matter probes share a leading wave response. Prescribed sources give consistent static and retarded forces, yet the wave fails a test of coupling to its own stress. A separate continuum model exhibits attraction between freely evolving packets. For counterpropagating streams of one species at velocities $\pm v$, the normalized forward exchange matrix has distance $2|v|^2$ from the positive semidefinite cone in maximum entry norm. In a lattice gauge model on a fixed physical energy window, if the weighted error in two commutators is $o(q)$ at each fixed odd harmonic of wave number $q$, the normalized sum of absolute responses, minimized over constant offsets, has a limit inferior of at least $1/4$. We specify the distinct hypotheses of these results. A common microscopic realization remains open.
\end{abstract}

\sub{One experiment to keep in mind}
Two laboratories measure the same resonance frequency and intensity. Each has tested its own detector against its own source. Now send a pulse from the first laboratory and listen in the second. Two independent copies of a wave would leave the second detector silent. A common wave could give a signal. Could a different physical mechanism give precisely the same signal?

\key{A stronger test replaces the pulse generator by matter in motion. Does the energy carried by that matter determine the strength of the signal? Does the wave's own energy obey the same rule?}

The laboratories themselves are made of matter. A unified theory must explain how their clocks, records and signals respond to the same geometry. This demand has a concrete consequence. In one model three readings agree on the energy of a wave, yet the wave fails to generate the stress response required by that energy (\atp{stress}).

{\smalltype\color{slate}\textbf{Keywords}\enspace Quantum measurement, relational dynamics, lattice gauge theory, emergent gravity, constraint algebra, inverse problems.}

\foot{\textbf{Research exposition}\enspace This paper can be read independently of \old{1}{Part I} \cite{LiI}. The principal sources are \va{1}{Volume 13} and \vb{1}{Volume 14} of the \href{\site}{second edition} \cite{LiII}. Numerical examples describe calculations or proposed tests. No experimental observations are reported.}

\head{map}{Three questions carried forward}{01\quad THE PROGRAM}
A reconstruction can take the preparations, operations and clock as given and ask what state space follows. Part I \cite{LiI} left open a harder physical question. Can a single dynamics supply these resources and govern the matter and geometry that they probe? A calculation with a prescribed source illustrates the gap. It tells us how a field responds to a source we specify. A theory of two freely moving bodies must also explain why their energy and motion supply that very source.

This article follows three questions from the first edition through Volumes 13 and 14 of the second \cite{LiII}. The results come from several models. We indicate each change of physical space, external controls or limiting procedure.

\sub{Where the second edition changes the answer}
\begingroup\smalltab
\begin{tabularx}{\linewidth}{@{}>{\bfseries\raggedright\arraybackslash}p{.185\linewidth}YY@{}}
\toprule
Question & \textbf{What can now be tested} & \textbf{What is still missing}\\
\midrule
O1\quad Physical realization & Compare two updates after a failed attempt. Test the surviving physical state with a question chosen later. & The same clock, memory and permitted couplings must implement the whole sequence.\\[5pt]
O2\quad One evolution & Compare radiation with static work. Test the stress of the wave and the algebra of local changes of time. & The required sources and geometric couplings must arise on a common physical space.\\[5pt]
O3\quad Independent observations & Reserve a propagation direction or use a second stream of the same species. Compute an error margin before the trial. & A microscopic theory must fix the couplings, supply both probes and control the errors.\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{Two deductions developed here}
\textbf{\pg{streams}{A. Two streams} (\atp{streams}).} In the normalized forward exchange of a single species at opposite velocities, the nearest positive semidefinite matrix differs from the tensor prediction by $2|v|^2$ in maximum entry norm. At $|v|=1/5$, an error below $0.04$ per entry suffices for a decision.

\textbf{\pg{weak}{B. Long waves} (\atp{weak}).} For the fixed-window measurement on \atp{locality}, let the weighted commutator error be $o(q)$ at each fixed odd harmonic $q=2\pi n/L$. Then $\liminf_{L\to\infty}\inf_a\sum_j|k_j-a|/(Lm_b)\ge1/4$. This conclusion allows a nonlocal coupling.

\sub{Reading paths}
\pg{earlier}{Starting point and apparatus, pp.~3--9}\sep\pg{flat}{Vacuum, waves and forces, pp.~10--20}\\
\pg{inverse}{Constraints, pp.~21--28}\sep\pg{reserve}{Predictions and open problems, pp.~29--30}\\
\pg{atlas}{Guide to the monograph, p.~31}\sep\pg{reading}{Related work and references, p.~32}

\foot{\textbf{Numbering}\enspace O1--O3 here name the three problems in \vol{11}{51}{Vol.~11, p.~51}, also discussed in \old{33}{Part I, \S33}. A link such as \vb{1482}{S10 P784} identifies a study and proposition in the monograph. A link such as \ov{77} instead opens a page of its theoretical overview.}

\head{earlier}{Why a static fit leaves time undetermined}{02\quad FROM PART I TO PART II}
The starting point is an operational equivalence. Two preparations describe the same state for a laboratory if every allowed continuation gives the same probabilities. The set of available comparisons gives this description its \emph{relational} character. Enlarging the set of continuations can split an equivalence class. On \atp{retry} a single flip does just that.

Part I compared the fastest packet speed with the minimum energy of a neutral particle--hole excitation. For the finite affine Hermitian symbol of \old{9}{Theorem 9.1}, let $h(n)$ be the speed bound and $\nu(k)$ the neutral edge. Under its spectral and filling assumptions, $\liminf_{t\to\infty}[\nu(tn)-th(n)]\ge0$ on a basis and its negatives determines a common Clifford form. That inference already presumes a clock, a momentum variable and a way to find the lowest accessible channel.

In the free-field calculation of Part I, finiteness of two vacuum coefficients and a massless Dirac sector force a positive curvature response with at most two positive mass levels. A third positive level permits the opposite sign. Even a completely determined coefficient leaves a question about motion. Which physical variable moves when the measured curvature changes?

\sub{A one-coordinate calculation}
Let $x$ describe one real distortion, $p$ its conjugate momentum and $J$ an applied force. For $a,b>0$ consider
\[
 H_{a,b}(J)=\frac{p^2}{2a}+\frac{b x^2}{2}-Jx .
\]
Holding $J$ fixed gives $x_{\min}=J/b$ and $E_{\min}=-J^2/(2b)$. Every static reading of this type is independent of $a$. Now let $J$ vary. The equation and the causal susceptibility in a fixed time unit are
\[
 a\ddot x+bx=J,\qquad
 \chi_{\rm ret}(\omega)=\frac{1}{b-a(\omega+\ii0)^2}.
\]
The pole fixes the ratio $b/a$. Given the equilibrium measurement, we can infer the inertia. Replacing $J$ by a force generated by another body requires yet another law.

\key{\textbf{What the example isolates.} A coefficient of the equilibrium energy can fix the cost of a distortion. To predict its motion we need a kinetic term. To predict who feels the resulting force we need a source law.}

In \old{22}{Part I, \S\S22--23}, changing transition amplitudes between geometric configurations preserved the calibrated response while changing the acceleration. The present calculation illustrates the logical freedom in that construction. The lattice calculations below compare independent ways of fixing it.

\foot{\textbf{Earlier results}\enspace See \old{3}{Part I, result table}, \old{9}{\S\S9--12} and \old{16}{\S\S16--21}. The oscillator is an illustration for this article. The free-field comparison uses minimally coupled scalars, Dirac fields and massive vectors.}

\head{retry}{What survives a failed attempt?}{03\quad MEASUREMENT AND FEEDBACK}
Consider two devices with a public bit and a private bit. At the first contact each reads the incoming bit $x$, stores $m=x$ privately, returns $x$ and reports that the attempt is unfinished. At the second contact the public bit has value $y$. Device A always reports zero. Device B reports the sum of $y$ and $m$ modulo two. Both return $y$.

\begingroup\smalltab
\begin{tabularx}{\linewidth}{@{}Yccc@{}}
\toprule
Between contacts & Returning bit & A reports & B reports\\
\midrule
Leave the bit alone & $y=x$ & $0$ & $x\oplus x=0$\\
Flip on failure & $y=1-x$ & $0$ & $(1-x)\oplus x=1$\\
\bottomrule
\end{tabularx}\par\endgroup

For either initial value, every visible stage of the undisturbed run agrees. A single common intervention distinguishes the devices with certainty. It sends a pair of bits into the second contact that the calibration never supplied.

\sub{A quantitative question for quantum devices}
A quantum instrument assigns an output state with its probability weight to each outcome \cite{DaviesLewis}. When a device keeps memory, the intervening operations also become arguments of the prediction \cite{Chiribella}, \cite{Pollock}. How far apart can the predictions be if even the visible instruments agree at every uninterrupted stage for all inputs?

S01 specifies a qubit port with three attempts. Apply a Pauli $X$ after each of the first two failures. Condition on reaching the first failure. An independent clock labels an intermediate or final collection, with respective weights $w$ and $1-w$. Compare the two outputs by half the trace norm of their difference, keeping histories and surviving data.

On the calibrated code, the second attempt stops with probability $q$ and continues with probability $r$. On that continuation the final attempt has click probability $Q$. The compressions of the two flips to their respective live codes are $\operatorname{diag}(a,1)$ and $\operatorname{diag}(1,h)$. Off those codes the success probabilities are free. This freedom is what the inserted flips can reveal.

\key{\textbf{S01 P104.} For the port of \va{9}{S01 \S2}, $a=h=4/5$ and $q=r=Q=1/2$, the maximum $R(w)$ with an idle reference equals the product-input maximum $P(w)$. For data marginal $\rho_D$ the observed distance satisfies
\[
 D_{\rm obs}\le P(w)-10^{-3}\lambda_{\min}(\rho_D),\qquad 0\le w\le1.
\]}

The smaller eigenvalue vanishes at any optimum, so an optimizer has pure data. Both optimizations allow the device pair to vary. Whether a reference helps with a prescribed pair is a different question.

\foot{\textbf{Volume 13}\enspace \va{8}{S01 P104}, \va{9}{port and clock weights}, \va{10}{reference columns}, \ov{50}. The bit example is illustrative. Some steps in the qubit result depend on integer certificates outside this edition. See \va{423}{S01.04} and \gd{32}.}

\head{clock}{A record with a measurable phase}{04\quad AN AUTONOMOUS CLOCK}
Can a clock that controls two attempts retain a signal even when their records have become classical? In S04 an excitation moves on a path of $M$ sites. Crossing a designated edge performs a gate. Crossing back undoes it. The final position therefore determines whether the ready flag is set, even after multiple returns.

\sub{Five histories and a sixth question}
Let $P_0,P_1$ be complementary rank-one data projections, extended by the identity on an idle reference. An attempt succeeds with probability $q$, with $r=1-q$. Recording the first success or two failures gives five ideal output blocks on input $\rho$,
\[
 \underbrace{qP_s\rho P_s}_{s=0,1},\qquad
 \underbrace{rqP_s\rho P_s}_{?s,\ s=0,1},\qquad
 \underbrace{r^2\rho}_{?\,?}.
\]
Their traces sum to $q+rq+r^2=1$. P62 attaches the same subnormalized memory state to every ready block. Its trace is the ready probability $1-\varepsilon_{\rm miss}$.

Prepare $(|00\rangle+|11\rangle)/\sqrt2$, choose the data $X$ basis and set $q=1/3$. The ideal history $?0$ of a first failure followed by outcome zero has weight $rq/2=1/9$. Now ask for readiness, this history and a positive memory $X$ reading together. Write $b_0,b_1$ for the clock waves on the two memory arms and $\Pi$ for the ready positions. The event has probability
\[
 p_{\rm joint}=\frac{\|\Pi(b_0+b_1)\|^2}{36}
 =\frac{1-\varepsilon_{\rm miss}+\Re\langle b_0,\Pi b_1\rangle}{18}.
\]

\key{At frequency ratio $\lambda=1/2$, the design with 32 level changes per arm gives $p_{\rm joint}\to(1+\cos\phi_\infty)/18\simeq0.102874$, where $\phi_\infty\simeq0.55152942$. Dephasing the memory in the arm basis removes the cross term. All five ready weights survive, while $p_{\rm joint}\to1/18$.}

\sub{How precise must the clock be?}
Use auxiliary levels $\{0,3,8\}$ and keep the unwrapped integrated phase bounded away from zero. Shift each arm's entire pattern independently by at most one site. The error is the worst half trace distance of the record and memory, including missed readiness. Under the S04 design constraints, 32 changes per arm is the smallest budget attaining order $M^{-5}$ with a phase calibrated for each layout. One common phase gives order $M^{-2}$ at that budget.

In the mechanical model of \va{210}{S05} let $h=4^{-m}$. Require $O(h)$ position accuracy for the last $1/m$ before readout under launch and static errors at most $ch$. With bounded force, energy and slot time and Hessian norm $O(m^2)$, the smallest Lipschitz constant of the design Hessian has order $1/(m^4h)$.

\foot{\textbf{Volume 13}\enspace \va{170}{S04 clock and error convention}, \va{171}{P57--P59}, \va{205}{P62}, \va{206}{Eq.~(39)} and \va{207}{additional errors}. See \ov{57} and \ov{80}. Implementing the two feedback flips of S01 would require a new clock program.}

\head{bell}{Where did the entanglement go?}{05\quad TESTING THE PHYSICAL OUTPUT}
Suppose a detector reports the correct sign but keeps some of the measured system in private memory. A later test with access to that memory may recover the entire input. How can we tell what survived on the physical system alone?

In the path model of S06 the physical states obey $Z_v\prod_{e\ni v}X_e=1$ at every vertex. Both sides of an endpoint cut can read the same sign. Operations on either side preserve it. Each sign sector carries $m$ free qubits on the larger side.

\sub{Three comparisons}
Prepare a trusted Bell pair of code registers. For input sector $s$, let $\omega_{s0}$ be the Bell overlap on the physical output and reference after discarding private memory, weighted by the probability of a correct record. Define $\Delta=1-(\omega_{00}+\omega_{10})/2$.

A unitary pulse acts within each sector on the free register alone. The final detectors may use private memory. Keep the trial type hidden through the pulse. Compare responses to calibrated transpose measurements on the reference, correcting for the frame and including a random sector check. Let $p$ and $p_{\rm late}$ be mismatch rates for a fixed question and a Pauli question disclosed after the pulse. Unflagged bypass trials test the same pulse on calibrated pairs, giving mismatch $\ell_c$.

\key{\textbf{S06 P92.} Use a uniform nonidentity Pauli axis, an independent uniform Pauli mask and a fresh uniform Clifford mapping the axis to the fixed question. With the detectors blind to axis, mask and seed, the optimal number $N$ of distinct late questions for a uniform bound satisfies
\[
 \Delta\le C(p+p_{\rm late}+\ell_c),\qquad N=\Theta(\log m).
\]
The count excludes repetitions and bypass settings.}

\sub{A test with 96 trials}
For the narrower class in \va{274}{Eq.~(10)}, the instrument stores $a$ qubits and applies a Pauli to them controlled by the remaining word. For a uniform axis P105 gives the main mismatch in each correctly recorded sector,
\[
 (1-2p_s)^2\le\frac{2^m}{2^{2a}(1-2^{-2m})}.
\]
At $m=10$, $a=8$, this gives $p_s\ge0.437499$ against zero for the ideal update. Allow systematic shifts of $1/64$. With threshold $7/32$ and 96 independent trials, each error probability is at most $\exp[-192(0.20312)^2]<0.00037$ by Hoeffding's inequality \cite{Hoeffding}.

\foot{\textbf{Volume 13}\enspace \va{262}{S06 physical space}, \va{263}{overlap}, \va{264}{information available to each terminal}, \va{265}{P92} and \va{295}{P105}. See \ov{59} and \ov{60}. The 96-trial comparison concerns the specified storage model.}

\head{noise}{What can finite precision identify?}{06\quad SPECTRAL WINDOWS AND RECONSTRUCTION}
A persistent signal can arise from a conserved observable or from motion too slow for the available clock. How long must an experiment run to distinguish these possibilities?

\sub{An unresolved line at zero frequency}
In the tilted Ising chain of S02 let $\nu$ be the spectral probability measure of the terminal Pauli $Z$ for the commutator with the Hamiltonian, using the normalized trace inner product. Fix the specified twelve terminal spins and, if present, the incoming bond of strength $1/8$. P57 reports, uniformly over the allowed prefixes,
\[
 0.777565186<\nu([-x,x])<0.777565190,
 \qquad 10^{-8}\le x\le10^{-6}.
\]
The same interval contains the triangularly averaged autocorrelation for durations $10^6$ through $10^8$. The numerical bounds rely on two integer matrices outside the published volumes.

Two scalar Jacobi continuations in P61 match the first 44 coefficients and these intervals. One has zero mass at frequency zero. The other places more than $0.7775651866$ there. Realizing either continuation by the specified spin interactions remains a separate question.

\sub{Two chains compatible with one record}
S03 changes the experiment. In an open Ising chain of length $n$, increase the first transverse field by $s\ge0$. Take fields $h_i$ and bonds $p_i/2$ with $1\le h_i,p_i\le2$. At each setting use the same mode polarization in $[0.4,0.6]$ for both candidates. For large $n$ and $0<t\le\sqrt n/4000$, P58 constructs chains at Frobenius distance $t$ between unshifted quadratic generators, with covariance records satisfying
\[
 \sup_{s\ge0}\|\Gamma_s-\Gamma'_s\|_F
 \le C(tn^{-14/5}+t^2n^{-5/2}).
\]

\key{\textbf{The midpoint argument.} Allow Frobenius error $\varepsilon>0$ at each setting. Choose
\[
 t=c\min\{\sqrt n,\ n^{14/5}\varepsilon,\ n^{5/4}\sqrt{\varepsilon}\}
\]
with $c$ small enough that each term on the right of the covariance bound contributes at most $\varepsilon$. The midpoint record fits both chains at every setting. The triangle inequality forces error at least $t/2$ on one generator.}

This lower bound on worst-case error survives even with access to every nonnegative shift. The optimal rate over the whole parameter box remains open.

\foot{\textbf{Volume 13}\enspace \va{117}{S02 P57}, \va{119}{matrix specifications}, \va{132}{P61}, \gd{32}, \ov{52}. For the second experiment see \va{148}{S03 P58}, \va{149}{generator convention}, \va{159}{P64}, \ov{54} and \ov{55}.}

\head{dimension}{How many directions are visible?}{07\quad TWO FINITE TESTS OF DIMENSION}
A crossing of energy levels can constrain the number of translation directions, as in \old{12}{Part I, \S12}. Can a response measured on finitely many directions do something similar? S07 P137 uses two tests on the same $m$-component block and the same $d$ real parameters. Neither a linear dispersion law nor a Clifford relation is assumed.

\sub{A lower bound from perturbations}
With the Hilbert--Schmidt norm, the traceless Hermitian $m\times m$ matrices form a real Euclidean space of dimension $n=m^2-1$, with $m\ge2$. Cover its radius-$r_0$ ball by an $\eta$-net. Each net point must lie within $\xi$ of the image of a common $L_p$-Lipschitz map ($L_p>0$) defined on a subset of a radius-$P_0$ ball in $\R^d$. Require for some $\ell>0$ that
\[
 (1+2P_0L_p/\ell)^{n-1}(\eta+\xi+\ell)^n<r_0^n .
\]
A maximal $\ell/L_p$-separated set of parameters has at most $(1+2P_0L_p/\ell)^d$ points by packing disjoint balls of half that separation. Its image covers the perturbation ball to radius $\eta+\xi+\ell$. Comparing volumes gives $d\ge n$.

\sub{An upper bound from the signs}
Let $D$ be an odd Hermitian matrix response on $S^{d-1}$ with operator Lipschitz bound $L_D$. For estimates with operator error $\delta$ on a chordal $h$-net require
\[
 \min_i \sigma_{\min}(\widehat D(q_i))>\delta+L_Dh.
\]
Thus $D$ is invertible everywhere. Connectedness fixes the numbers of positive and negative eigenvalues. Oddness exchanges them, so they are equal.

Project $D$ onto the traceless directions perpendicular to $J=\mathrm{diag}(m-1,-1,\ldots,-1)$. The resulting odd map into $\R^{n-1}$ has a zero by Borsuk--Ulam \cite{Matousek}, since $d-1\ge n-1$. There $D=\alpha I+\beta J$. For $m\ge3$ at least $m-1>m/2$ eigenvalues share a sign, a contradiction. For $m=2$ and $d>3$, projecting onto all three traceless directions would similarly force a scalar.

\key{Hence $m=2$ and $d=3$. Extending this conclusion to a common physical space requires identifying the calibrated block across probes and bounding leakage into unseen modes.}

\foot{\textbf{Volume 13}\enspace \va{325}{S07 P137, Eqs.~(33)--(34)}, \va{326}{common calibration} and \ov{63}. A separate experiment reserves one direction for testing on \atp{reserve}.}

\head{rep}{What does a neutral meter count?}{08\quad INTERNAL SYMMETRY AND THE APPARATUS}
Even unlimited observation time can leave the internal action ambiguous. In S08 P81, with conjugate layers and zero mirror strength, a particle--hole transformation replaces one copy of an antitriplet $D$ by its conjugate while preserving all readings on corresponding ground inputs for the specified undirected hopping, mass, link and neutral controls. Access to a directed transfer changes the experiment.

\sub{Counting invariant triples}
Take the compact connected actions admitted by the cell minima and invariant-space tests of \va{339}{S08 \S2}. The carrier $W$ has three copies each of $Q,L,J$, respectively a quark doublet, a lepton doublet and a singlet under the derived group. Write $d,u$ for the multiplicities of the two antitriplet types $D,U$. The charges of $(Q,L,J,D,U)$ are $(1,-3,6,2,-4)$. Fix $\dim(\C^2\otimes W)=90$ including spin.

With no additional types, the invariant triples in $\bigwedge^3(\C^2\otimes W)$ come from $LLJ,QDL,DDU$. The alternating weak or color tensor makes the remaining paired indices symmetric. Their total count is
\[
 D_{30}=\binom{7}{2}6+6(2d)6+\binom{2d+1}{2}(2u).
\]
This gives 468 for $(3,3)$ and 350 for $(2,4)$. Allowing extra types brings the nearest rival to 466.

\sub{Two settings remove an unknown gain ratio}
Let $T$ create a particle and a hole at opposite ends of a directed bond. The amplitudes of $T^3/6$ are third minors. Averaging the transport over the group projects onto the invariant triples. The squared Hilbert--Schmidt norm of that projector equals its rank $D_{30}$.

\key{The ideal neutral meter couples to signal and reference with amplitudes $g\sqrt{D_{30}}$ and $20h$. Exchange $g,h$ on a fresh preparation. Conditional on either output, the two signal fractions satisfy
\[
 \frac{f_1}{1-f_1}=\frac{g^2D_{30}}{400h^2},\qquad
 \sqrt{\frac{f_1f_2}{(1-f_1)(1-f_2)}}=\frac{D_{30}}{400}.
\]}

On the prescribed even torus with mirror strength $0\le M\le2$, a physical ground input, $0.04\le g,h\le0.06$ and electric strength $\Lambda\ge10^{12}$, P84 bounds the outcome error in total variation by $1.5\times10^{-5}$ through time $1.1$. With the prescribed size, output and sampling tests, P85 selects $d=u=3$ with no extra types and faithful image $(SU(3)\times SU(2)\times U(1))/\mathbb Z_6$ within this class. The cubic coupling is assumed. The light spectrum remains open.

\foot{\textbf{Volume 13}\enspace \va{343}{S08 P80}, \va{344}{P81}, \va{345}{P82}, \va{346}{P83}, \va{347}{P84}, \va{348}{P85}, \va{360}{count} and \va{363}{nearest rival}. See \ov{64} and \ov{65}.}

\head{flat}{Which vacuum is being tested?}{09\quad ONE COUPLING ACROSS BOXES}
Choosing a coupling separately in each box can track a level crossing. Physical matching requires one coupling at which the proposed vacuum and particle counts survive as the boxes grow.

\sub{A test at identity links}
In S09 fix the links to the identity. In an even cube of side $N$ let $F_N,G_N$ be the minimum energies for charges $Q\ge1$, $Q\le0$ respectively. As the mass $m$ runs over the common interval in \va{368}{S09, \S1}, put $f_N=N(F_N-G_N)$. This function starts negative. Let $a_N$ be its first zero and $M_\star=\liminf_{N\to\infty}a_N$ along even sides. Matching at $M_\star$ requires a unique neutral ground state at zero momentum and the specified counts at fixed rescaled energy cutoffs.

There is a useful reduced test. Freeze the eight first-shell momenta in one layer, retaining the interacting layer. Let $\alpha_N,\beta_N$ be the two reduced minima. Write $[z]_u^v=\min(v,\max(u,z))$, $u=\pi/\sqrt3$, $v=2u$. Track the highest gap reached so far and its largest loss at the next size,
\[
 b_N(m)=\Big[\max_{y\le m}N(\alpha_N(y)-\beta_N(y))\Big]_u^v,
 \qquad d_L^S=\max_m [b_L(m)-b_{2L}(m)]_+ .
\]
Define $d_L$ by using $f_N$ in the same formula. Restoring the shell gives $|d_L-d_L^S|=O(L^{-2})$ by \va{369}{S09, \S2}. Suppose $\sum_i d^S_{2^iL_0}<\infty$. Choose a late size on this chain with remaining full loss below $v-u$. Matching implies $f_N(M_\star)\to\sqrt3\pi>v$, so at a sufficiently late such size the full record reaches $v$ at a fixed $m<M_\star$ by continuity. Every later full record on that chain exceeds $u$ at $m$. Since each $f_N$ starts negative, every later first tie is at most $m$, contradicting the liminf.

\sub{What remains to estimate}
\va{413}{P72} replaces the loss by a nonnegative functional $H_L$ of signed boundary currents as eight cubes are joined. The optimization retains all earlier masses. For the deletion size $k=2\lfloor (L/\log L)^{1/3}/2\rfloor$ it gives
\[
 |d_L^S-H_L|\le C(\log L)^{-3/2}.
\]
These errors are summable along $L=2^iL_0$, so the two series converge or diverge together. Estimating the currents in absolute value can lose the cancellation.

\key{A bound $H_L\le C(\log L)^{-1-\delta}$ for any $\delta>0$ would suffice to rule out matching, since $\log(2^iL_0)$ grows linearly with $i$. A bound of order $1/\log L$ alone leaves the question open.}

\foot{\textbf{Change of physical space}\enspace See \va{367}{S09, Eq.~(1)}, \va{390}{P65} and \va{419}{the remaining bound}. With dynamical gauge links on a periodic box the central Gauss law forces total charge zero. The positive-charge comparison then loses one of its two sectors.}

\head{spectrum}{What does a count of states establish?}{10\quad EXCITATIONS IN THE PHYSICAL SPACE}
Restore link degrees of freedom on an even periodic cube of volume $V=L^3$. In the S07 model the matter has two layers with fermionic antiperiodic signs. Require invariance under the internal gauge group at every vertex. The energy variable is $K=H-E_0$, where $E_0$ is the minimum on that physical space. There are two different spectral questions.

\sub{At a fixed energy cost per insertion}
Let $\Lambda>0$ be the electric coefficient. Wind the charge-six determinant character of $(\bar3,1)_2$ around an elementary square $n$ times. For the loop multiplier $W_x$ and signed central electric circulation $S_x$, the change in energy is
\[
 W_x^{-n} K W_x^n=K+e_n+12\Lambda n S_x,\qquad e_n=144\Lambda n^2 .
\]
The constant counts four edges with charge shift $6n$ each. A separate family of invariant odd operations supplies the parity choice. Filtered insertions and their translates allow a lower bound at every allowed total momentum.

For fixed positive couplings, a fixed energy-density ceiling $D_*>0$, $0<a<1<b$ and large fixed $n$, \va{316}{P129} bounds the rank in $[jae_n,jbe_n]$ in each such sector from below by $V^{j-1}\gamma^j/j!$ for a constant $\gamma>0$ whenever $j\ge1$ and $(j-1)be_n\le D_*V$. Taking $j=\lfloor\delta V\rfloor$ with sufficiently small $\delta>0$ gives at least $2^j/V$, since $j!\le j^j$. The lower endpoint grows with the volume.

\sub{At a shrinking energy cost per insertion}
For a normalized extended profile with $\sum_\alpha|f_{x\alpha}|^2\le D/V$, suppose a gauge-invariant odd field $A(f)$, linear in $f$ with $\operatorname{supp}A(f)\subseteq\operatorname{supp}f$, with $\|A(f)\|\le\|f\|_2$, satisfies on a definite-parity ground vector
\[
 \|\one_{[a'T,b'T]}(K)A(f)\Omega\|^2\ge w>0,\quad 0<a'<b'.
\]
The bound must be uniform as $T$ decreases and $LT$ grows. It excludes purely elastic weight. Under the locality and transfer estimates of \va{307}{P123} and \va{308}{P124}, disjoint cells of side comparable to $1/T$ yield at least $\exp(d_3VT^3)$ states in $[d_1VT^4,d_2VT^4]$ in each parity for suitable positive constants.

\key{The fixed-scale count leaves the crucial premise of the second argument open. For instance, a uniform spectral gap $\Delta>0$ is compatible with a large number of states at high energies. Once $b^\prime T<\Delta$, the displayed projection vanishes and the second argument cannot start.}

\foot{\textbf{Sources}\enspace \va{301}{S07, physical Hilbert space}, \va{308}{P124}, \va{311}{P126} and \va{316}{P129}. The test of the proposed bare field at $M=2,\Lambda=1$ is discussed in \ov{62}. The next model changes the links again.}

\head{shape}{Where does the wave energy go?}{11\quad THE INTERACTING VACUUM}
A count of available states leaves a question about their visibility. How much energy can a specified probe deliver to the slow part of the spectrum? We now fix the internal gauge links to the identity and examine a model in which the spatial frame fluctuates.

\sub{The input to the calculation}
On a periodic cube of even side $L$, let $h_x$ be a real symmetric traceless matrix. At momentum $k$ write $d_j=e^{\ii k_j}-1$ and $\lambda(k)=|d|$. Project onto $\widehat h(k)d=0$ and delete the mean. This leaves two polarizations at each nonzero momentum. With $p_h$ conjugate to these coordinates the Hamiltonian is
\[
 H=\frac{p_h^2}{A}+\frac{D_0}{4}\|\nabla_{\rm lat} h\|^2
   +M P_b+\dd\Gamma\big(\mathcal K(e(h))\big).
\]
Here $A,D_0,M>0$. The last two terms penalize departures from an on-site singlet in one layer and describe fermion hopping in a positive frame of determinant one. The two fermion layers have fifteen flavors and antiperiodic signs on all three seams. H05 uses a smooth cutoff $0\le\rho_0(s)\le1$ with $s=|h_x|/\kappa^{2/3}$. Its support lies in $(1/4,3)$. It equals one on $[1/2,2]$ and is strictly smaller for $s>2$. The outer edge satisfies
\[
 1-\rho_0(2+y)=b(y)e^{-\alpha/y}\quad(y>0\text{ small}),
 \qquad b(0)>0,\quad \alpha>0 ,
\]
with $b$ smooth up to zero. The estimates use large $\kappa$ and $L\ge\kappa^{25/6}$.

\sub{What survives on the scale of the box?}
Put $G=H-\min\operatorname{spec}H$. Write $\Omega$ for a purification of the uniform ground trace. For a unit spatial profile $\ell$, put $X=\sum_x\ell_x(e(h_x)^2)_{12}/(\sqrt2\kappa)$ and $\nu(J)=A\|\one_J(G)G^{1/2}X\Omega\|^2$. At fixed couplings $\nu$ has bounded mass. For any fixed $a>0$, P59 gives
\[
 \int\frac{a}{L\Delta+a}\,\dd\nu(\Delta)\longrightarrow0
 \quad\Longleftrightarrow\quad
 \nu((0,C/L])\longrightarrow0\quad\text{for every fixed }C>0 .
\]
On the interval the integrand is at least $a/(C+a)$. Above it the same number bounds the integrand from above. Take the large box limit first, then increase $C$.

\key{For a \emph{linear} neutral unit shape wave, P224 puts a positive fraction of its energy weight above a fixed positive frequency at sufficiently long wavelength and fixed large $\kappa$. Both lower bounds depend on $\kappa$. The next experiment sends $\kappa$ to infinity.}

\foot{\textbf{Volume 14}\enspace \vb{5}{H05 and the cutoff hypothesis, (1)--(3)}\sep\vb{6}{The two readings, (4)--(6)}\sep\vb{54}{P59}\sep\vb{460}{P224, (526)}. Comparing the two spectral tests also requires controlling the change of observable.}

\head{shared}{Do fifteen probes share a wave?}{12\quad CROSS RESPONSES}
At one frequency let each of fifteen probes register weight $\alpha>0$. Two possible matrices of spectral weights are
\[
 S_{\rm separate}=\alpha I_{15},\qquad
 S_{\rm shared}=\alpha\,{\bf e}{\bf e}^{\st},\qquad
 {\bf e}=(1,\ldots,1)^{\st}.
\]
The probes have identical individual spectra in this example. The difference of two probe amplitudes has weight $2\alpha$ in the first experiment and zero in the second. This simple subtraction tests the off-diagonal entries.

\sub{Two matter readings in the same vacuum}
Keep H05 with the cutoff and size assumptions on \atp{shape}. Let $\kappa\to\infty$, put $K=\kappa^{-1/96}$ and take even $L\ge K^{-416}$. For $K\le\lambda(k)\le2K$ set
\[
 c=\sqrt{D_0/A},\qquad \omega=c\lambda(k),\qquad
 I=\{\Delta:|\Delta/\omega-1|\le K^6\}.
\]
Use one unit neutral tensor profile $a$ on the momentum pair $k,-k$. The operator $R_i(a)$ of P302 is a finite-range fermion bilinear in flavor $i$, built with a double commutator of the frozen hopping matrix. Both operators act on the fermions. At fixed $b>4c+1$ form the columns
\[
 U_i=\kappa\sqrt A\,\one_{[0,bK]}(G)G^{1/2}R_i(a)\Omega .
\]
The amplification is part of the test. For the limiting map $C$ from a matter input to a tensor force and the transverse traceless projection $\Pi$, P472 gives
\[
 \big(\langle U_i,\one_I(G)U_j\rangle\big)_{ij}
 =\|\Pi Ca\|^2{\bf e}{\bf e}^{\st}+o(1).
\]
The mean operator norm of the error over the shell tends to zero. The estimate compares each column to a shape column before taking inner products. At a fixed visible profile there is one leading flavor direction. Varying the profile resolves both polarizations. For example, the difference of two flavor readings has zero leading weight because its coefficient vector is orthogonal to $\mathbf e$.

\sub{When does the signal arrive?}
A narrow peak alone gives no front velocity. For the point readings and signed combinations in P481--482, suppressing every difference of equal-area time windows before arrival in every direction would erase the static response too. The spatial form of the applied control matters.

\foot{\textbf{Volume 14}\enspace \vb{575}{P302}\sep\vb{742}{Spectral band}\sep\vb{779}{Scaling (830)}\sep\vb{799}{P470}\sep\vb{800}{P471}\sep\vb{801}{P472}\sep\vb{816}{P482}. Concentration in $I$ permits a small displacement of the line. Even an arbitrarily small shift of an atom can change a spectral measure by order one in total variation.}

\head{retard}{What does a conserved source excite?}{13\quad THE RETARDED RESPONSE}
Change the experiment from a pair of point readings to a pair of distributed controls. Work in $y=Kx$ and $u=cKt_{\rm mic}$ with the joint limit on \atp{shared}. A symmetric source $T=(\rho,j,S)$ specifies density, current and spatial stress. At frequency $z$ and momentum $p$ conservation reads
\[
 p\cdot j=z\rho,\qquad Sp=zj.
\]
A compact way to generate these relations uses $J(p)v=p\times v$. With $q=(z,p)$ and a symmetric $6\times6$ matrix of potentials $C_0$, set
\[
 L_q=\begin{pmatrix}p^{\st}&0\\ zI&J(p)\end{pmatrix},
 \qquad \widehat T=L_q\widehat C_0 L_q^{\st}.
\]
Indeed $(-z,p^{\st})L_q=0$. P513 proves the converse for smooth compact conserved sources in an open convex space-time region, with compact potentials inside it.

\sub{Work between two laboratories}
Take smooth potentials with disjoint compact supports. Their derivatives couple to a matter observable and to the projected shape momentum. Here compact support refers to the applied profiles \emph{before} projection in \vb{869}{(908)}. Write $S_2:S_1=\sum_{ij}(S_2)_{ij}(S_1)_{ij}$ and set
\[
 N(T_2,T_1)=S_2:S_1-2j_2\cdot j_1+\rho_2\rho_1
 -\tfrac12(\tr S_2-\rho_2)(\tr S_1-\rho_1).
\]
For the normalized, time-integrated retarded commutator, P514 gives the limit
\[
 \frac{2}{D_0}\int
 \frac{N(\overline{\widehat T_2},\widehat T_1)}
 {|p|^2-(z+\ii0)^2}\,\frac{\dd z\,\dd^3p}{(2\pi)^4}.
\]
This vanishes when the receiver misses every future null cone from the source. Overlapping time intervals are allowed. For the retarded kernel $g(u)=\one_{u>0}\sin(|p|u)/|p|$, the identity $|p|^2g=-g''+\delta_0$ explains why an endpoint term enters the velocity response. After spatial projection it can affect separated laboratories.

\sub{Can the same source be held at rest?}
A stationary control has a different support problem. For smooth compact data in a convex spatial region with divergence-free $j$ and symmetric divergence-free $S$, P519 gives three necessary and sufficient conditions
\[
 \int \rho=0,\qquad \int y\rho=0,\qquad \int y\times j=0.
\]
A positive core consequently needs compensation. We can measure its cost.

\foot{\textbf{Volume 14}\enspace \vb{865}{Units and support}\sep\vb{866}{P513}\sep\vb{868}{Pairing (905)}\sep\vb{869}{Control (908)}\sep\vb{870}{P514}\sep\vb{875}{Zero delay}\sep\vb{879}{P519}. The coefficients in the external control are chosen in constructing the experiment.}

\head{held}{What does it cost to move a source?}{14\quad AN INDEPENDENT STATIC TEST}
Let $E_{12},E_1,E_2,E_0$ be the minima of the controlled Hamiltonian with both controls, either one alone and neither. The difference $I=E_{12}-E_1-E_2+E_0$ cancels each separate cost. This experiment uses no time integral.

\sub{From four minima to a spatial kernel}
Place disjoint smooth compact spatial potentials in a periodic cell of scaled side $P$. In (915) sample the applied profiles without the factor $K^3$ of the pulse experiment and correct each to zero mean. Take $P/K$ even and dividing $L$, with $L$ as on \atp{shared}. For applied strength $K^{55}\le\alpha\le K^{49}$ put $\sigma=\alpha^2/K^2$. With spatial transforms of the stationary data, P520 gives
\[
 \lim_{P\to\infty}\lim_{K\to0}\frac{P^3 I}{L^3\sigma}
 =-\frac{2}{D_0}\int
 \frac{N(\overline{\widehat T_2},\widehat T_1)}{|p|^2}
 \frac{\dd^3p}{(2\pi)^3}.
\]
Both one-sided translation derivatives converge as well. The density coefficient in $N$ is $1/2$. The kernel agrees with the zero-frequency limit on \atp{retard} after accounting for the sign of the minimized energy.

\sub{Sending the compensating densities away}
Use two positive radial cores of masses $m_i$ at distance $r$ greater than the sum of their radii. Add two translated copies to each, at distances $R,2R$ outward, with relative weights $-2,1$. Each triple has zero mass and dipole.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\smalltype,inner sep=1pt}]
\draw[slate] (.6,0)--(12.8,0);
\foreach \x/\labeltext/\col in {.6/+1/slate,2.55/-2/accent,4.5/+1/blue,8.9/+1/blue,10.85/-2/accent,12.8/+1/slate}{
 \fill[\col] (\x,0) circle (2.8pt);
 \node[above=3pt,text=\col] at (\x,0) {$\labeltext$};}
\foreach \a/\b/\lab in {.6/2.55/R,2.55/4.5/R,4.5/8.9/r,8.9/10.85/R,10.85/12.8/R}{
 \draw[slate,<->,>=Stealth] (\a,-.3)--(\b,-.3) node[midway,fill=white] {$\lab$};}
\end{tikzpicture}
\end{center}
\vspace{-7pt}
The mean of $1/|y|$ on a sphere equals its value at the center when the ball avoids the origin. Averaging twice thus reduces each pair to its centers. Convolving the weights gives the coefficients of $(1-X)^4$. Hence
\[
 E_R=-\frac{m_1m_2}{4\pi D_0}
 \sum_{j=0}^4\frac{(-1)^j\binom4j}{r+jR}
 =-\frac{m_1m_2}{4\pi D_0}
 \int_0^\infty e^{-rt}(1-e^{-Rt})^4\,\dd t .
\]
The integral is positive and decreasing in $r$. At fixed $r$, sending $R$ to infinity gives $-\partial_r E_R\to-m_1m_2/(4\pi D_0r^2)$. At fixed $R$ the integral instead decays as $24R^4/r^5$ for large $r$.

\foot{\textbf{Volume 14}\enspace \vb{880}{P520, (915)--(916)}\sep\vb{882}{P521, (917)--(918)}\sep\vb{883}{Order of limits}. The translation moves the entire second control. The masses specify applied density profiles. The next tests ask which physical excitations can supply their own source.}

\head{stress}{Can the wave source its own field?}{15\quad THE ENERGY OF THE WAVE}
Prepare the H05 shear packet of \vb{974}{P561} by applying a sine of a linear field observable to $\Omega$ and normalizing. Its scaled energy law approaches that of one quantum. For $y=Kx$ and bounded $\tau=Kt_{\rm mic}$, three vacuum-subtracted local energy readings divided by $K^4$ converge to the same density $e$. Yet the force per unit packet energy on smooth transverse traceless tests supported away from zero spatial transfer tends to zero.

\sub{What can be inferred from energy alone?}
A conserved symmetric stress $S$ for this density must satisfy
\[
 \partial_\tau^2 e=c^2\partial_i\partial_j S_{ij}.
\]
Average in time with a smooth compact test of integral one, writing $\bar S$ for the result. Suppose it is a finite tensor measure in space. A reference stress $S^0$ from the free wave has spatial integral
\[
 H_P=\frac{1}{A V_P}\int
 \frac{\xi\xi^{\st}}{|\xi|^2}|P(\xi)|^2\,\dd^3\xi,\qquad
 \tr H_P=E=\int e\,\dd^3 y,
\]
where $P$ is the packet's momentum profile and $V_P$ its positive normalization in (987). Subtraction gives $n^{\st}(\widehat{\bar S}-\widehat{\bar S^0})(rn)n=0$ for every unit $n$ and $r>0$. Continuity at zero and polarization force $\int\bar S=H_P$.

Choose $P$ concentrated near $\pm e_1$ away from zero. Then $D=e_1e_1^{\st}-e_2e_2^{\st}$ satisfies $D:H_P\ge\delta E$ for some $\delta>0$. This $D$ is transverse and traceless for transfers along $e_3$. The nonzero contraction persists near that axis at small transfers, contradicting any fixed nonzero proportionality to the vanishing drive.

\sub{Changing the interaction}
Now change to a continuum problem motivated by self-coupling \cite{Deser}. Let $F$ be the Euler derivative of a cubic density and $\Pi$ the transverse traceless projection. For fixed $g\ne0$, require $\Pi F=g\Pi S$ and local quadratic currents and stresses satisfying both conservation laws in \vb{1014}{(1034)} with the measured energy, for every smooth free wave $Q$ with compact Fourier data away from zero. For constant coefficients, pairwise metric contractions and at most two derivatives in the cubic density, P580 gives
\[
 \mathcal L_3=\frac{gD_0}{2}
 \big(Q_{ij}\partial_iQ:\partial_jQ+
 2Q_{ij}\partial_b Q_{ia}\partial_a Q_{jb}\big).
\]
The classification is modulo integration by parts and terms vanishing on transverse traceless fields. The stress requirement is an extra input and leaves $g$ undetermined.

\foot{\textbf{Volume 14}\enspace \vb{974}{P561}\sep\vb{976}{P562}\sep\vb{977}{P563}\sep\vb{979}{P564}\sep\vb{981}{P565}\sep\vb{1014}{Stress test}\sep\vb{1016}{P580}. The cubic calculation changes the dynamics. Deriving this coupling from a common microscopic law remains open.}

\head{packets}{Attraction after the controls stop}{16\quad THE MOMENTUM OF FREE PACKETS}
For freely evolving matter, the force can be read from the rate of change of momentum. Consider a separate continuum Hamiltonian with shear speed one, positive scalar masses and a fixed spatial Fourier cutoff. We can omit one interaction and repeat the preparation.

\sub{Which term is being tested?}
Suppose the shear carries the only propagating pole and the full response on compact conserved sources is prescribed by the pairing on \atp{retard}, now with strength $\chi=2g^2/D_0$. For retarded shear data and the specified receiver coupling, matching time-integrated work on conserved histories selects a representative among instantaneous quadratic source forms,
\[
 H_4=-\tfrac{\chi}{2}(T,\mathcal I T)_x,\qquad
 \widehat{(\mathcal I T)}_\rho(p)=
 \frac{\widehat\rho(p)+\tr\widehat S(p)}{2|p|^2}.
\]
Here the pairing integrates over space and (1104) gives the remaining components. Since the scalar source is quadratic, this term is quartic. The positive completion (1108) keeps its leading contribution. The inverse spatial operator is an input. Its factor $1/|p|^2$ matters even at zero velocity, where a transverse shear wave alone would miss the density term.

\sub{A comparison at the same clock readings}
For families $i=1,2$ take nonzero real radial Schwartz profiles $f_i$ with smooth compact Fourier support. Put $F_i(y)=W^{-3/2}f_i((y-X_i)/W)$, $X_1-X_2=Rn$, $|n|=1$. The two real fields within family $i$ have mass $m_i>0$ and initial data
\[
  (\phi_{i1},\pi_{i1})=\epsilon(F_i,0),\qquad
  (\phi_{i2},\pi_{i2})=\epsilon(0,m_i F_i).
\]
The two families may have different masses. Start with zero shear and shear momentum, $R=W^{3/2}$ and $0<\epsilon\le W^{-5}$. Write $\epsilon^2 E_i$ for the initial free energies.

\key{For the canonical matter momenta, P624 gives uniformly over $0\le u\le W^2$
\[
 \frac{R^2}{\epsilon^4E_1E_2}\frac{\dd P_1}{\dd u}
 =-\frac{g^2}{4\pi D_0}n+O(W^{-1/2}).
\]
The other family has the opposite leading rate. Removing the added interaction while keeping the cubic vertices yields $O(W^{-1})$ for both normalized rates (P625).}

The density kernel is $1/(8\pi |y|)$. Replacing each radial packet by its total energy in the leading gradient costs relative order $W/R$. The comparison lasts $\sqrt W$ initial crossing times, yet the unscaled impulse is only $O(\epsilon^4/W)$. Even this force law leaves the common metric question on \atp{metric} and the test on \atp{streams} open.

\foot{\textbf{Volume 14}\enspace \vb{1133}{P621}\sep\vb{1137}{Positive completion, P623}\sep\vb{1140}{Initial data (1109)}\sep\vb{1141}{P624}\sep\vb{1145}{Density gradient}\sep\vb{1146}{P625}. Deriving this constraint interaction from the microscopic H05 dynamics remains open.}

\head{metric}{Do two species see the same metric?}{17\quad A MIXED MATTER TEST}
Suppose two instruments agree that certain changes of the background do no work. Could the changes amount to different displacements for the two instruments? A calculation with massive fields gives a precise answer.

At each constant setting of ten controls $z$, let two real fields of distinct positive masses have actions
\[
 S_a=-\tfrac12\int\big(A_a^{\mu\nu}(z)\partial_\mu\phi_a\partial_\nu\phi_a+
 m_a^2 B_a(z)\phi_a^2\big)\,\dd^4x,\qquad a=1,2 .
\]
Here $B_a>0$, $A_a$ is symmetric and all coefficients are smooth functions of the controls alone. Use $g_a=(A_a/B_a)^{-1}$ as coordinate charts on a connected patch with a common time direction. At a reference point $z_0$ take $g_a=\eta=\operatorname{diag}(-1,1,1,1)$ and $B_a=1$.

\sub{The freedom left by two free fields}
Call a smooth compact change $v=\delta z$ invisible if its action variation vanishes on every free solution of either species. Require the complex span of the Fourier values of these joint changes to have dimension at least four at each transfer in an open common spacelike region at every setting. The result of \vb{1303}{P681} is
\[
 B_a=\sqrt{|\det g_a|},\qquad g_2=c g_1+(1-c)\eta,\qquad c\ne 0\ \text{constant}.
\]
There really is such freedom. Generate $\delta g_1$ by an infinitesimal coordinate displacement $X_1$ of compact support. Since the matrices are constant in spacetime, $\delta g_2=c\,\delta g_1$ is generated by $X_2=c g_2^{-1}g_1X_1$. Each free action is stationary under its own displacement on solutions.

\sub{An arbitrarily weak interaction compares the displacements}
Add $-\varepsilon\int C(z)\phi_1^2\phi_2^2\,\dd^4x$ with $C>0$. Require the same changes to do zero work through first order for arbitrary initial data, including the induced change of the solutions. Polarizing the two squared fields at transfers $k,q-k$ gives
\[
 D\log C[\widehat v(q)]=\ii k\cdot\widehat X_1(q)+\ii(q-k)\cdot\widehat X_2(q).
\]
At fixed $q$, varying $k$ through an open set forces agreement of the displacements there. Freedom of $X_1$ implies $g_2=cg_1$, hence $c=1$ by calibration. The right side is now the Fourier transform of $\partial_\mu X_1^\mu$, the variation of $\log\sqrt{|\det g_1|}$. As the transfer and displacement vary, these tests span all ten control directions, giving $C=C(z_0)\sqrt{|\det g_1|}$.

\foot{\textbf{What was fixed}\enspace \vb{1300}{S10, pp.~1300--1305} and \vb{1306}{P682}. The argument fixes the volume factor and metric of this matter action. A curvature coupling could involve derivatives of the controls and lies outside the test.}

\head{simplex}{A competing theory with positive waves}{18\quad THE INFORMATION IN CROSS RESPONSES}
A nonzero cross response rules out two completely uncoupled laboratories. Does it identify their common field? Return to the lattice transition tensors of \vb{1263}{P666} with unit wave speed. We compare retarded exchange for \emph{every pair of distinct species}, even at nonzero on-shell transfers.

Use the Euclidean Frobenius product $S:T$ on real symmetric $4\times4$ matrices. The tensor numerator $N$ of \atp{retard}, now written as $\mathcal N$ on full spacetime tensors, has the form
\[
 \mathcal N(S,T)=S:\mathcal B T,\qquad
 \mathcal B T=\eta T\eta-\tfrac12\eta\tr(\eta T).
\]
The operator is symmetric and $\mathcal B^2=I$. Its three time--space directions and the line through $\eta$ have eigenvalue $-1$. Six directions have eigenvalue $+1$. Denote the two orthogonal projections by $P_-,P_+$.

\sub{How the species labels absorb the minus sign}
For $s\ge 2$ species take the vertices of a regular simplex in the sum-zero subspace of $\R^s$. With $\mathbf u=(1,\ldots,1)^\st$, set
\[
 r_b=\sqrt{s}\,(e_b-\mathbf u/s),\qquad
 L_bT=P_+T\ \oplus\ (r_b\otimes P_-T).
\]
Each vertex has squared length $s-1$, and any two distinct vertices have inner product $-1$. Consequently
\[
 (L_bS)\cdot(L_dT)=\mathcal N(S,T)+s\,\delta_{bd}(P_-S):(P_-T).
\]
Give the $6+4(s-1)$ components independent positive wave energies with the same scalar dispersion. Couple species $b$ through $L_b$. The common retarded wave inverse multiplies precisely this dot product. The construction in \vb{1352}{P701} implements these couplings on the shifted grids with finite range.

\key{Every distinct-species exchange in this family misses the second term. With the same species at both ends it can contribute. This is why the choice of the receiver matters even when the full transfer dependence is known.}

For two species, ten positive components suffice. The four negative directions enter with opposite signs at the two ends. These extra waves may transform under rotations. The example assumes species-dependent vertices. It does not reproduce a vacuum with just two polarizations.

\foot{\textbf{Counting modes}\enspace See \vb{1353}{S10, Eq.~(1254)} and \vb{1354}{P702} for minimality under the regular forward hypotheses. Compare the shared leading response on \atp{shared} with the stronger inverse question on \atp{inverse}.}

\head{streams}{Two streams of one species}{19\quad A FINITE ACCURACY TEST}
Prepare transitions of one species with forward group velocities $v,-v$ in a band as in \vb{1280}{S10, \S551}. For small $p\perp v$, choose the central momenta $k_\pm(p)$ so that
\[
   \int_{-1/2}^{1/2}\nabla E(k_\pm(p)+s p)\,\dd s=\pm v .
\]
Near rest the invertible Hessian permits this centering. The energy difference across each transition is then $\pm v\cdot p=0$ exactly. Take $p\to0$. Divide out the positive exchange strength $\chi$, charge factors and both forward energies. A normalized stream carries $t(v)=(1,v)^\st(1,v)$ with $(1,v)$ a row. Thus
\[
 \mathcal N(t(v),t(w))=(1-v\cdot w)^2-\tfrac12(1-|v|^2)(1-|w|^2).
\]
Writing $u=|v|^2$, $a=(1-u)^2/2$ and $z=(1,-1)^\st/\sqrt2$, we obtain
\[
 T=\begin{pmatrix} a&a+4u\\a+4u&a\end{pmatrix},
 \qquad z^\st Tz=-4u .
\]
The four entries refer to separate exchange preparations, with wave speed set to one. A model with regular real forward vertices and a common positive scalar propagator gives a positive semidefinite Gram matrix on these two velocities.

\sub{Corollary A. Distance to the positive semidefinite cone}
For any positive semidefinite $G$, we have $z^\st Gz\ge 0$. With $\|E\|_{\max}=\max_{i,j}|E_{ij}|$, the estimate $|z^\st Ez|\le 2\|E\|_{\max}$ gives the lower bound of \vb{1356}{P703}. Equality holds for the rank-one matrix shown below.
\[
 \min_{G\succeq 0}\|T-G\|_{\max}=2u,\qquad
 G_*=(a+2u)\begin{pmatrix}1&1\\1&1\end{pmatrix}.
\]
Indeed each entry differs from its target by $2u$. This proves sharpness for the $2\times2$ data alone. Other velocities impose further conditions.

\key{\textbf{An error budget.} Suppose the centered tests exist at $|v|=1/5$. The two distinct entries of $T$ are $0.4608$ and $0.6208$. For reported data $Y$, the contrast $-z^\st Yz$ has ideal value $0.16$ for the tensor law and nonpositive for any positive semidefinite matrix. A decision threshold of $0.08$ separates them if the total absolute error in each entry is strictly below $0.04$ under either hypothesis.}

An energy bounded below on a constrained physical space can produce this negative quadratic reading. The step that fails for such a theory is the representation of the source response by an ordinary Gram matrix.

\foot{\textbf{Range of the test}\enspace \vb{1354}{P702}, \vb{1356}{P703} and \vb{1369}{P715}. The minimizing matrix and decision rule are deductions here. Include errors in extrapolating to the forward limit. These data concern exchange, not stream trajectories.}

\head{inverse}{Inferring the equations from transport}{20\quad THE INVERSE PROBLEM}
Work at leading homogeneous order in three spatial dimensions. Here $d$ is a real wave vector, distinct from the forward difference on \atp{shape}. Start with six components of a symmetric spatial tensor $h$ and their canonical momenta $P$. The quadratic Hamiltonian has a constant kinetic matrix, a potential matrix homogeneous of degree two in $d$ and an optional mixed matrix linear in $\ii d$. The only leading drive is $-h:S/2$ in real notation. Exclude extra propagating fields and explicit long-range source energies.

\sub{Why four independent rows appear}
Allow any number of constraints of the form
\[
 A_h(d)h+A_P(d)P=B_\rho\rho+B_j j+B_S S
\]
with constant source columns. Require a nonempty plane preserved from every compatible point. At each sufficiently small $d\ne0$, \vb{1363}{P708} uses linear combinations of sixteen energy-normalized transitions of \vb{1263}{P666} from a positive even finite-range band with nonsingular Hessian at rest. They let us vary $(\rho,j,S,\dot S)$ independently at a time, subject to
$\dot\rho=-\ii d\cdot j$ and $\dot j=-\ii Sd$. These are numerical histories.

Varying $\dot S$ in the differentiated equations forces $B_S=0$. A static density effect requires $B_\rho\ne 0$. Suppose $B_\rho\rho+B_j j=0$. Start with $h=P=S=0$. Both field derivatives then vanish, so $B_\rho\,d\cdot j=0$ for every direction. Thus $j=0$ and $\rho=0$. The four columns are independent. Varying the stress and the initial momenta in turn fixes the remaining rows up to redundancy in \vb{1364}{P709}.

\sub{What fixes the normalization?}
Assume the constrained vacuum energy is bounded below at every nonzero mode and the static minimum is $-\chi/(4r^2)$ at unit density in one direction, $r=|d|$, $\chi>0$. Use time reversal with $h$ even and $P$ odd, or the reciprocity test of \vb{1367}{P712}. Unit speeds on three axes and the three pairwise bisectors fix the six entries of the speed quadratic form. Up to a canonical momentum shift to $p$, \vb{1369}{P714} then gives
\[
 (r^2I-dd^\st):h=2\chi\rho,\qquad -2\ii p d=j .
\]
The shifted kinetic map is $p\mapsto4\chi(p-I\,\tr p/2)$. The four commuting constraints and their gauge directions leave $12-2\cdot4=4$ phase dimensions, hence two polarizations. This reconstruction fixes the leading generator within the chosen class. It does not determine the higher orders.

\foot{\textbf{The next step}\enspace \vb{1363}{S10, Eqs.~(1261)--(1262)} and \vb{1366}{Eq.~(1266)}. We now replace commuting numerical sources by the operators of an interacting matter system and ask which terms can still be matched.}

\head{bracket}{When the source is an operator}{21\quad THE QUANTUM CONSTRAINT TEST}
On \atp{inverse} the density, current and stress were numbers supplied as functions of time. Now let the matter system generate them. Two local displacements performed in opposite orders can leave different states. Does the proposed geometry account for their difference?

\sub{The first term that tests the order of operations}
A lapse $N$ specifies how far to advance local time. A shift $\beta$ specifies a spatial displacement. For a test $X=(N,\beta)$ take the additive expansion
\[
 C_X=g_X+\varepsilon(G_X+m_X)+\varepsilon^2(K_X+w_X)+\cdots .
\]
Here $g_X,G_X,K_X$ act on geometry alone, $m_X$ on matter alone, and $w_X$ is linear in the metric perturbation $h$ and its momentum $P$, with matter operators as coefficients. Write $\delta_X z=[z,g_X]/\ii$ for the variation of a geometric variable.

Let $s(X,Y)$ be the prescribed displacement from composing the two tests to bracket order. Subtract $\ii\varepsilon C_{s(X,Y)}$ from $[C_X,C_Y]$. At second order the part acting on matter, modulo multiples of its identity, is
\[
 R(X,Y)=[m_X,m_Y]-\ii m_{s(X,Y)}
                   +\ii(\delta_Y w_X-\delta_X w_Y).
\]
Indeed, $[g_X,w_Y]=-\ii\delta_Xw_Y$ and the separate geometric and matter terms commute. Conservation of a numerical source leaves the first commutator undetermined.

\sub{What does an energy cutoff test?}
For an external spectral projection $\Pi$, a product contains two contributions,
\[
 \Pi m_Xm_Y\Pi=(\Pi m_X\Pi)(\Pi m_Y\Pi)+\Pi m_X(1-\Pi)m_Y\Pi .
\]
The second term records visits to intermediate states outside the window. Even within the window, the choice of allowed \emph{outputs} can matter just as much.

\key{In the two-layer model with identity links let $T=L^{-1/40}$, $\Lambda=T^\alpha$, $0<\alpha<2/17$. For the transverse shifts in \vb{1455}{P769} let $P_T$ select the specified parity family and $Q_0$ the rest of the excitation window $[0,\Lambda/4]$. The filtered residual satisfies
\[
 \|P_T R_fP_T\|\le C T^{4-11\alpha},\qquad
 \inf_{\psi\in{\rm ran}\,P_T,\ \|\psi\|=1}\|Q_0R_f\psi\|\ge c_m T^{-18}.
\]
The controls extend across the box. The growing norm collects many distinct outgoing modes.}

With moving links the probes must themselves respect the Gauss law. We next construct a test on a physical energy window of fixed width.

\foot{\textbf{Scope}\enspace \vb{1387}{S10, \S596} and \vb{1388}{P726} specify the expansion and the displacement rule. We use the commutator convention of \vb{1401}{Eq.~(1298)}. For the distinct roles of intermediate and outgoing states see \vb{1457}{P770} and \ov{75}.}

\head{eliminate}{Eliminating the spatial generator}{22\quad TWO CHANGES OF LOCAL TIME}
Work on a periodic cubic lattice of large even side $L$. Use two fermion layers with antiperiodic signs on all three seams, as in \va{301}{S07, Eq.~(1)}. Fix positive electric and singlet couplings $\lambda,M$. Link variables have group $(SU(3)\times SU(2)\times U(1))/\mathbb Z_6$. Restrict the product of the Haar link space and matter Fock space to vectors invariant under local gauge transformations.

\sub{Which part of the energy is fixed?}
Write $n_e=-\ii X_{e0}$ for central electric momentum and $D_e=-\sum_\alpha X_{e\alpha}^2$ for the untruncated electric square in invariant link derivatives. Use
\[
 H=\lambda\sum_e D_e+V,\qquad
 A_N=\lambda\sum_{e=(x,y)}\frac{N(x)+N(y)}2D_e+\sum_x N(x)F_x .
\]
The multiplication operator $V$ includes hopping, the singlet interaction and a term $\lambda^{-1}(1-\Re\tr Q(g_\square)/6)$ per square, with $Q=(3,2)_1$ and $g_\square$ the oriented link product. The $F_x$ may redistribute $V$ with $\sum_x F_x=V$. Require smooth, even, gauge-invariant Hermitian densities with range, term counts, coefficients and required derivatives bounded uniformly in $L$.

\sub{An identity independent of the choice of current}
Use $t=(1,0)$, $m_t=H$, $m_N=A_N$ and $m_\beta=D[\beta]$. Write $R_N=R(t,N)$ and $R_\beta=R(t,\beta)$. For $N=N(x_1)$ let $\partial N$ be the forward difference on link centers and $\Delta N$ the centered second difference. Define the two responses of the time coupling by
\[
 U_g=w_t\big(0,g(E_{22}+E_{33})/(2\chi)\big),\qquad
 V_g=w_t(2gE_{11},0),
\]
where $E_{ij}$ are matrix units. The lapse changes $P$ by $-(E_{22}+E_{33})\Delta N/(2\chi)$, and the gradient shift changes $h$ by $2E_{11}\Delta N$. The target displacements are $\partial N$ and zero, respectively. Thus
\[
 R_N=[H,A_N]-\ii D[\partial N]-\ii U_{\Delta N},\qquad
 R_{\partial N}=[H,D[\partial N]]+\ii V_{\Delta N}.
\]
Commuting the first equation with $H$ and adding $\ii$ times the second cancels $D$. With $B_g=\ii[H,U_g]+V_g$ we obtain
\begin{equation}
 [H,R_N]+\ii R_{\partial N}=[H,[H,A_N]]-B_{\Delta N}. \label{eq:elimination}
\end{equation}
If the compression of the right-hand side to a physical energy window has a nonscalar part, redefining the spatial current cannot make both bracket errors scalar on that window. The current has canceled even if it acts across the whole box.

\foot{\textbf{S10 P776}\enspace See \vb{1471}{Eqs.~(1380)--(1381)} and \vb{1472}{Eq.~(1382)}. The identity holds between physical energy eigenvectors. The electric principal part and the variations in \vb{1387}{Eq.~(1282)} are essential inputs.}

\head{loop}{Three squares detect a first difference}{23\quad A GAUGE-INVARIANT MEASUREMENT}
The geometric term in \eqref{eq:elimination} acts on a second difference of $N$. Can the other term respond to a \emph{first} difference? Put $Z_N=[H,[H,A_N]]$ and draw a unit square $r$ in the $12$ plane, starting from the origin along $e_1$. Attach two $23$ squares to its opposite vertical edges. Orient both attached edges along $+e_2$ and call the sum of the two new cycles $p$.

\begin{center}
\begin{tikzpicture}[font=\smalltype,>=Stealth]
 \fill[wash] (0,0) rectangle (3.6,1.45);
 \foreach \x in {0,3.6}{
    \draw[accent,thick] (\x,0)--++(.88,.54)--++(0,1.45)--++(-.88,-.54);
    \draw[accent,thick,->] (\x+.88,1.37)--(\x+.88,.95);
    \draw[accent,thick,->] (\x+.09,.1)--(\x+.09,1.38);}
 \draw[blue,line width=1pt] (0,0) rectangle (3.6,1.45);
 \draw[blue,very thick,->] (0,1.13)--(0,.44);
 \draw[blue,very thick,->] (3.6,.44)--(3.6,1.13);
 \draw[blue,very thick,->] (1.46,0)--(2.23,0);
 \node[blue] at (2.04,.73) {$r$};
 \node[below] at (0,-.02) {$x_1=0$};
 \node[below] at (3.6,-.02) {$x_1=1$};
 \node[align=left,anchor=west,text width=7.05cm] at (5.21,.91) {{\color{blue}\textbf{Front face.}} The left and right edges have opposite signs in $r$.\\[4pt]{\color{accent}\textbf{Side faces.}} Both shared edges point up in $p$. Their contributions cancel unless their weights differ.};
\end{tikzpicture}
\end{center}
\vspace{-8pt}
\sub{A coefficient that survives redistribution}
Regard cycles as signed edge vectors. Write $a_e=(N(x)+N(y))/2$ on edge $(x,y)$. The opposite orientations in $r$ give
\[
 p\cdot r=0,\qquad r\cdot r=4,\qquad (ap)\cdot r=N(1)-N(0).
\]
A loop multiplier $W_c$ built from the determinant of $(\bar 3,1)_2$ shifts the central electric momentum on edge $e$ by $6c_e$. Apply $\nabla_c Z=W_c^*ZW_c-Z$ for $c=r,p$ in succession. Each linear electric insertion contributes $12\lambda$ times the corresponding momentum.

Select Fourier index $r$ under independent central rotations of the links in the three squares. In \vb{1473}{P777} two terms vanish by $p\cdot r=0$, including the term containing the choice of $F_x$. The oriented face contributes $-F/(12\lambda)$ from $V$, with $F=\tr Q(g_r)$. The remaining coefficient is
\[
 -(12\lambda)^2(r\cdot r)((ap)\cdot r)\frac{-F}{12\lambda}
      =48\lambda [N(1)-N(0)]F .
\]

\sub{Keeping the external states at bounded energy}
Use a physical ground vector $\Omega$ of definite momentum and parity. Pair with $F\Omega$. The resulting functional reads $\Lo_\infty(Z_N)=48\lambda\|F\Omega\|^2[N(1)-N(0)]$, with $\|F\Omega\|^2\ge c_0>0$ uniformly in $L$.

\key{\vb{1475}{P779} filters energy transfers at $b$ on five bounded operators individually. They supply the two loops, their joint inverse and the two rotated external states. A nested commutator kills scalars. Each external vector starts from $\Omega$ and gains at most $A=5b$ in energy. Thus for $P_A=\one_{[0,A]}(H-E_0)$ and physical minimum $E_0$,
\[
 |\Lo_b(Z)|\le C |Z|_A,\qquad |Z|_A=\inf_{z\in\C}\|P_A(Z-zI)P_A\|.
\]}
\foot{\textbf{Fixed ceiling}\enspace \vb{1474}{P778} gives the coefficient. The uniform approximation in \vb{1476}{P780} allows \vb{1479}{P781} to choose a single finite $b$ for all sufficiently large boxes. The filter acts on the probes, leaving the products inside $Z_N$ intact.}

\head{locality}{Why a local time coupling falls short}{24\quad A FIXED PHYSICAL ENERGY WINDOW}
Take one slice at a time. Use centered representatives $-L/2\le j<L/2$ and define
\[
 N_j(x)=\one_{\{x_1=j\}},\qquad
 f_j=\Lo_b([H,[H,A_{N_j}]]),\qquad k_j=\Lo_b(B_{N_j}).
\]
The filtered measurement has a uniformly positive first moment. More precisely, for one sufficiently large fixed $b$, \vb{1479}{P781} gives
\[
 \sum_j f_j=0,\qquad m_b=\sum_j j f_j\ge m_*>0,\qquad
 \sum_j(1+|j|)^s|f_j|\le C_s\quad (s\ge 0).
\]
The constants are independent of $L$. The first equality follows from $\sum_j A_{N_j}=H$. For the unfiltered probe the first moment is the loop coefficient on \atp{loop}. Its survival at finite $b$ uses the uniform spatial tail estimate in \vb{1476}{P780}.

\sub{Two real waves with different error weights}
Let $q=2\pi n/L>0$ be small and $d=2\sin(q/2)$. Take $N=\sin(qx_1)$ on sites and $\gamma=e_1\cos(qx_1)$ at link midpoints. Then $\partial N=d\gamma$ and $\Delta N=-d^2N$. Put
\[
 E_L(q)=|R_N|_A+d\,|R_\gamma|_A .
\]
On the spectral window, $H-E_0$ has norm at most $A$, so the compression of $[H,R_N]$ has norm at most $2A|R_N|_A$. Apply $\Lo_b$ to \eqref{eq:elimination} and use the third absolute moment to replace $\sum_j f_j\sin(qj)$ by $q m_b+O(q^3)$. Keeping the relative sign gives
\begin{equation}
 \left|q m_b+d^2\sum_j k_j\sin(qj)\right|\le C_b E_L(q)+Cq^3 . \label{eq:signed}
\end{equation}

\sub{Where locality enters}
For each unit component of $h$ or $P$, suppose $w_t$ has bounded range and a bounded number of terms $X^*aY$ per site. Here $X,Y$ are identities or single invariant link derivatives, with smooth even coefficients $a$ satisfying the uniform bounds in \vb{1476}{Eq.~(1389)}. The estimates also cover the commutator in $B$, giving $\sum_j|k_j|=O(1)$. Its contribution in \eqref{eq:signed} is $O(q^2)$. Thus $E_L(q)\ge c q$. Even $\sum_j|k_j|=o(L)$ suffices at $q=2\pi/L$.

\key{The weights matter. To evade the bound one would need both $|R_N|_A=o(q)$ and $|R_\gamma|_A=o(1)$ for unit amplitudes. A residual merely tending to zero in the first test could still be large enough to account for the entire signal.}

\foot{\textbf{S10 \vb{1481}{P783} and \vb{1482}{P784}}\enspace See also \vb{1483}{p.~1483}. The window enforces the internal Gauss law. It may be large. The conclusion neither supplies a bound on a shrinking window nor assumes a completed gravitational reduction.}

\head{space}{How far would the response reach?}{25\quad EXACT CLOSURE AND DISTANCE}
Suppose the two residuals vanish modulo scalars throughout $P_A$ for every lapse depending on $x_1$ and its gradient shift. Testing \eqref{eq:elimination} on successive slices gives the periodic Poisson equation
\[
 f_j=k_{j+1}-2k_j+k_{j-1}=(\Delta k)_j .
\]
The mean of $k$ is invisible. With centered representatives use
\[
 G(j)=\frac{|j|}{2}-\frac{j^2}{2L},\qquad
 \Delta G=\one_{\{0\}}-1/L,\qquad k=\text{constant}+G*f .
\]
For $1\le j\le L/2$ and $|\ell|\le j$, the difference $G(j-\ell)-G(-j-\ell)$ is exactly $-(1-2j/L)\ell$. For the other $\ell$, the error in this approximation is at most $2|\ell|$ by the Lipschitz bound. Summing against $f_\ell$ and using its moments gives, for each $s>0$,
\[
 k_j-k_{-j}=-(1-2j/L)m_b+O_s((1+j)^{-s}).
\]

\begin{center}
\begin{tikzpicture}[x=22cm,y=2.35cm,font=\smalltype]
 \fill[wash] (.125,-1.05) rectangle (.25,.03);
 \draw[slate] (0,.05) -- (0,-1.055) (0,0) -- (.515,0);
 \draw[densely dashed,rulecol] (0,-.5) -- (.25,-.5);
 \foreach \x/\n in {.125/{1/8},.25/{1/4},.5/{1/2}}{
    \draw[slate] (\x,0)--(\x,.033) node[above] {$\n$};}
 \foreach \y/\n in {0/0,-.5/{-1/2},-1/{-1}}{
    \draw[slate] (0,\y) node[left] {$\n$}--(-.004,\y);}
 \draw[blue,very thick] (.008,-.984)--(.5,0);
 \draw[accent,line width=2.5pt] (.125,-.75)--(.25,-.5);
 \node[right] at (.52,0) {$j/L$};
 \node[anchor=west,blue] at (.29,-.86) {$(k_j-k_{-j})/m_b$};
\end{tikzpicture}\par
{\smalltype\color{slate}Leading term for positive $j/L$ away from zero. The value at $j=0$ itself is zero.}
\end{center}

For $L/8\le j\le L/4$ the absolute difference is at least $m_*/3$ for large boxes. A probe of fixed support before filtering thus requires a response at distances proportional to the box size.

\textbf{Total response under exact closure.} Write $k=a+G*f$. On $|\ell|\le j$ expand $G(\pm j-\ell)$ about $\pm j$ on the corresponding quadratic branch. The quadratic remainder sums to $O(L^{-1})$. The tail costs $O((1+j)^{-2})$ by the same Lipschitz estimate and third moment. Hence
\[
 k_{\pm j}-a=\mp(1/2-j/L)m_b+O\big(L^{-1}+(1+j)^{-2}\big).
\]
Summing absolute values gives an upper bound $Lm_b/4+O(1)$, including $k_0-a=O(1)$ by the first absolute moment. Pairing opposite sites gives the matching lower bound for every constant. Thus $\inf_z\sum_j|k_j-z|=Lm_b/4+O(1)$.

\sub{Approximation and translations}
For $e=f-\Delta k$, the error in each paired difference is at most $(L/4)\sum_j|e_j|$. Thus $o(1/L)$ total slice error preserves the macroscopic difference. The comparison in P786 realizes the profile with all three uniform spatial charges set to zero.

\foot{\textbf{S10 P782}\enspace \vb{1480}{pp.~1480--1481} for the exact profile, \vb{1483}{p.~1483} for errors and \vb{1484}{P785} through \vb{1486}{P787} for the comparison. The plotted quantity is a measured matrix element of a coupling. It is not a force between particles.}

\head{weak}{A test using finitely many harmonics}{26\quad A CONSEQUENCE FOR APPROXIMATE CLOSURE}
The pointwise argument on \atp{space} uses all one-dimensional lapses. What follows from just a few sine waves? Allow $w_t$ to be nonlocal. In each box use one coupling, the same $k_j$ for all tests and the fixed filter $b$ of \atp{locality}.

\sub{Corollary B. A lower bound from odd harmonics}
Fix $J\ge1$. Let $q_n=2\pi n/L$ and assume $E_L(q_n)=o(q_n)$ for each odd $1\le n\le J$. Put $D_L=\inf_a\sum_j|k_j-a|/(Lm_b)$. Then
\begin{equation}
 \liminf_{L\to\infty}D_L\ge
 \frac{2}{\pi^2}\sum_{\substack{1\le n\le J\\ n\ {\rm odd}}}
                     \frac{1-n/(J+1)}{n^2}. \label{eq:harmonics}
\end{equation}
If the hypothesis holds for every fixed odd $n$, then $\liminf D_L\ge1/4$.

\textbf{Proof.} Divide \eqref{eq:signed} by $q_n m_b$. Since $m_b\ge m_*>0$ and $d/q_n\to1$, the coefficient $Ld^2/q_n$ tends to $2\pi n$. Thus
\[
 \frac{1}{L m_b}\sum_j k_j\sin(2\pi n j/L)\longrightarrow -\frac{1}{2\pi n}.
\]
Take the Fej\'er mean of $-\operatorname{sgn}(\sin(2\pi x))$ on the unit circle,
\[
 F_J(x)=-\frac4\pi\sum_{\substack{1\le n\le J\\ n\ {\rm odd}}}
       \left(1-\frac{n}{J+1}\right)\frac{\sin(2\pi n x)}{n}.
\]
The convolution kernel $(J+1)^{-1}|\sum_{r=0}^J e^{2\pi\ii r x}|^2$ is nonnegative with integral one. Expanding the square gives the indicated weights. Thus $|F_J|\le1$. Oddness makes the grid sum zero, so $D_L\ge|\sum_j k_j F_J(j/L)|/(Lm_b)$. Taking limits term by term gives \eqref{eq:harmonics}. Now let $J\to\infty$ and use $\sum_{n>0,\ n\ {\rm odd}}n^{-2}=\pi^2/8$. No uniformity in $n$ is needed. \hfill$\square$

\sub{The best bound from frequencies one and three alone}
Put $t=\sin(2\pi x)$, $v=\sqrt{2/3}$. Checking the endpoints and $\pm v$ gives $|P(t)|\le1$ on $[-1,1]$ for $P(t)=(3v^2t-t^3)/(2v^3)$. The identity $4t^3=3t-\sin(6\pi x)$ gives
\[
 P(t)=\frac{5\sin(2\pi x)+\sin(6\pi x)}{8v^3},\qquad
 \liminf D_L\ge\frac{5+1/3}{16\pi v^3}=\frac{1}{2\pi v}\simeq0.195.
\]
The inequality follows by testing against $P$ on the grid. Its mean is zero, so subtracting any constant from $k$ leaves the two sine moments unchanged.

For sharpness at the level of these two moments, take $k_j=-Lm_b/(2\pi v)$ at one site with $\sin(2\pi j/L)\to v$ and zero elsewhere. The third harmonic at that site tends to $3v-4v^3=v/3$. Both limits hold, and the median is zero, so $D_L=1/(2\pi v)$.

\foot{\textbf{Scope of the deduction}\enspace We use the signed identity in the proof of \vb{1481}{S10 P783}. The one-site example is a sequence of response data. It need not be realizable by a physical generator.}

\head{line}{A long charged path costs energy}{27\quad WHICH PARTICLE CAN CARRY THE SIGNAL?}
The long spatial response just derived is a requirement on a generator. A different question concerns states. Could one take a successful particle test with the links fixed, restore gauge invariance by joining its endpoints with a line, and use the result at the same low energy?

\sub{What the electric square sees}
Let $\Gamma$ be an oriented path of length $\ell$ with no repeated edges. Use the endpoint separation hypothesis of \vb{1487}{P788}, which allows disjoint cubes of each fixed large side at the endpoints without internal path edges, eventually as $\ell$ grows. Take normalized joint translation and parity eigenvectors $\psi\in{\rm ran}\,\one_{[0,E_\ell]}(H-E_0)$ on the physical space, with $E_\ell=o(\ell)$.

Write $S=\sum_{e\in\Gamma}\gamma_e n_e$ for the signed central electric field along the line, with orientation signs $\gamma_e$. The determinant transport in a neutral charge-six hopping insertion $A_\Gamma$ shifts $n_e$ by $6\gamma_e$. Consequently
\[
 (n_e+6\gamma_e)^2-n_e^2=36+12\gamma_e n_e,
 \quad
 [H,A_\Gamma]=\lambda A_\Gamma(36\ell+12S)+O(1).
\]
For a single hop with fixed orbital at each end, the bounded remainder comes from the endpoint matter terms. The flux estimate in P788 makes the weight with $|S|/\ell>4/3+\delta$ tend to zero for every $\delta>0$. The spectral comparison in \vb{1491}{P789} then gives, for $0<\epsilon<20$,
\[
 \big\|(1-\one_{I_\ell}(H-E_0))A_\Gamma\psi\big\|\to 0,\qquad
 I_\ell=[(20-\epsilon)\lambda\ell,(52+\epsilon)\lambda\ell].
\]
The endpoints come from $36\pm12(4/3)$. An individual orbital may have zero weight. For any $\delta>0$, \vb{1492}{P790} provides a finite family of endpoint choices with limiting lower total weight at least $1-\delta$ in this band.

\sub{Why this matters for the low-energy test}
For fixed $\lambda>0$ the lower endpoint diverges. By the triangle inequality any fixed finite sum of these insertions with uniformly bounded coefficients loses its projection onto every fixed low-energy window. This rules out the indicated single-line dressing of the particle--hole probe in \vb{1493}{S10, \S646} under the stated limits.

\key{The insertion is even in fermion parity. The odd-field hypothesis on \atp{spectrum} concerns a different observable and remains open. The argument also leaves open screened endpoints and sums over a growing number of paths. It gives no lower bound on the optimized static potential.}

\foot{\textbf{Two distinct requirements}\enspace \vb{1493}{S10, \S646}, \ov{78} and \ov{79}. A replacement particle must have low-energy weight. A replacement coupling must separately pass the signed measurement in \eqref{eq:signed}.}

\head{reserve}{A direction left out of the fit}{28\quad A PREDICTION BEFORE THE MEASUREMENT}
Here is a second way to reserve a test, complementary to \atp{streams}. Keep all data on the body diagonal out of calibration. For a periodic free fermion box use the Pauli matrices $\sigma$, $u=(1,1,1)$, $\sigma_u=\sigma\cdot u/\sqrt3$, $n=10^{15}$ and $T=\pi/(2n)$. Compare
\[
 H_0(p)=\sigma\cdot\sin p,\qquad
 H_1(p)=H_0(p)+0.6T\sigma_u\prod_{j=1}^3\sin(np_j).
\]
Every coordinate plane erases the extra term. At $p=\pm Tu$, it contributes $\pm0.6T\sigma_u$. Both models have finite hopping range. Apply the propagation bound of \va{323}{S07, \S23} to $H_0$ with speed bound 9 and tail tolerance $10^{-24}$.

\sub{From a plane wave to a binary trial}
The input has weight $w=0.8$ in this two-component orbital and $0.2$ in a decoupled flat orbital at energy one. Use a product of normalized first Dirichlet sines of side $\lceil10^8/T\rceil$ in an even box more than four times as wide. Let $\Sigma_q$ be the matrix spectral measure of signed energy divided by $T$ at modulation $Tq$. Weight it by $w_s(x)=\operatorname{sinc}^4(sx/2)$, $s=10^{-5}$, with $\operatorname{sinc}(x)=\sin(x)/x$.

At $q=0,\pm e_i,\pm(e_i+e_j)$ for $i<j$, compare $\int x^k w_s(x)\,\dd\Sigma_q(x)$ for $k=0,1,2$ with $wI,w\sigma\cdot q,w|q|^2I$, respectively. Both ideal models pass at tolerance $10^{-5}$ in operator norm. Allow another $10^{-5}$ measurement error per matrix. Choose a unit vector $y$ with $\sigma_u y=y$ and reserve the signed mean
\[
 J=\tfrac12\sum_{\alpha=\pm1}\alpha\int\sin(x/2)w_s(x)\,
 y^*\dd\Sigma_{\alpha u}(x)y .
\]
The predicted means are within $0.013$ of $w\sin(\sqrt3/2)$ for the short-range inference and $10^{-5}$ of $w\sin((\sqrt3+0.6)/2)$ for the competitor. The intervals below include an additional systematic allowance of $0.005$.

\begin{center}
\begin{tikzpicture}[x=73cm,y=1cm,font=\smalltype]
 \draw[rulecol] (.58,0)--(.751,0);
 \draw[slate,densely dashed] (.679,-.17)--(.679,.79);
 \node[above,slate] at (.679,.73) {Threshold};
 \foreach \a/\b/\col/\lab in {.591/.628/blue/Short range,.730/.741/accent/Competitor}{
 \draw[line width=3pt,\col] (\a,.25)--(\b,.25);
 \node[above,\col] at ({(\a+\b)*.5},.41) {\lab};
 \foreach \x in {\a,\b}{\draw[\col] (\x,.35)--(\x,-.08);}}
 \foreach \x in {.591,.628,.679}{\node[below] at (\x,-.08) {0\x};}
 \node[below left,inner sep=1.4pt] at (.730,-.08) {0.730};
 \node[below right,inner sep=1.4pt] at (.741,-.08) {0.741};
\end{tikzpicture}
\end{center}
\vspace{-6pt}
The threshold $0.679$ leaves a margin of $0.051$ on each side. Given the calibration guarantees, for $20\,000$ independent $\{-1,1\}$ trials at a fixed mean, the probability of a wrong decision for either model is at most $\exp[-20\,000(0.051)^2/2]<5.1\times10^{-12}$ by \cite{Hoeffding}.

\foot{\textbf{Design study}\enspace \va{322}{S07 P134}, \va{328}{P140} and \ov{82}. The box and clock are extremely large. The binary readout assumes a controlled one-particle evolution and two-path interference. It is an example of separating predictions before collecting data.}

\head{priorities}{What would count as unification?}{29\quad THE THREE OPEN PROBLEMS}
Unification requires agreement across experiments. The energy of a packet should fix its gravitational coupling. Static work should agree, with the energy sign accounted for, with the zero-frequency limit of the retarded response. The clock used to prepare a record should govern the operation it triggers.

\sub{O1\quad Put the apparatus inside the theory}
Build the three-attempt instrument of \atp{retry} on a clock that can implement the feedback gates. A separate mechanical model shows why this matters. In \va{210}{S05} a stored outcome orients the next mount. Disconnecting the archive changes the probability of bypass followed by perpendicular loading from $1/4$ to zero while preserving the first outcome frequencies. With the quantum clock the required error estimate must cover the residual state on each branch, an idle reference and the question selected after the pulse. A list of outcome probabilities cannot certify these properties.

\sub{O2\quad Find states and generators that work together}
A decisive next calculation would put a neutral excitation with nonvanishing low-energy weight and the geometric generators on the same physical space. Retain the three uniform translations. If a modified theory adds $Y_N$ to the right of \eqref{eq:elimination} on the same window, keeps $\sum_j|k_j|$ bounded and achieves $E_L(q)=o(q)$, it must supply
\[
                 \Lo_b(Y_N)=-q m_b+o(q).
\]
This follows by applying the signed test of \eqref{eq:signed}. A current redefinition cancels from \eqref{eq:elimination}, and a scalar is invisible. Changing the electric energy or the physical reduction requires computing the measurement again. In either case the resulting law must also explain the packet force and the stress of the wave itself.

\sub{O3\quad Let the theory risk a wrong prediction}
Fix couplings, units and detector responses on independent records. Then use the same law to prepare the two streams and predict all four readings of \atp{streams}. Control the errors due to the box, the finite transfer, the preparation and the detector. A measured response outside the predicted range would give a reason to revise that law.

\key{The aim is a single microscopic dynamics from which the apparatus, the accessible particles and a universally coupled geometry can all be calculated. The second edition gives several ways for a candidate to fail. Finding one that passes them together is the central open problem.}

\foot{\textbf{Return to the questions}\enspace See \ov{80}, \ov{81} and \ov{82}, with \ov{58} for the mechanical comparison and \vb{1493}{S10, Eq.~(1407)} for the signed test. The ordering of the next calculations is a proposal.}

\head{atlas}{Where to find the arguments}{30\quad SOURCE GUIDE}
Part I \cite{LiI} covers the first twelve volumes. The second edition \cite{LiII} adds two volumes with ten studies. To follow one thread, use the \href{\ed/overview.pdf}{82-page theoretical overview} and the \href{\ed/guide.pdf}{32-page guide}. The links below use the PDF page within a volume. A proposition number is local to its study.

\sub{Volume 13\quad Physical Realization, Measurement and Gauge Structure}
\begingroup\smalltab
\begin{tabularx}{\linewidth}{@{}lYll@{}}
\toprule
\textbf{Study}&\textbf{Question or construction}&\textbf{Volume pages}&\textbf{Here}\\\midrule
\va{8}{S01}&Two feedback gates and an idle reference&\va{7}{7--95}&\atp{retry}\\
\va{97}{S02}&Spectral windows and zero frequency&\va{96}{96--146}&\atp{noise}\\
\va{148}{S03}&Recovering a chain from endpoint control&\va{147}{147--167}&\atp{noise}\\
\va{169}{S04}&Placement errors in an autonomous clock&\va{168}{168--208}&\atp{clock}\\
\va{210}{S05}&Mechanical feedback and readout precision&\va{209}{209--259}&\atp{priorities}\\
\va{261}{S06}&A question selected after a unitary pulse&\va{260}{260--298}&\atp{bell}\\
\va{300}{S07}&Spectral counts, dimension and a reserved test&\va{299}{299--336}&\atp{dimension}, \atp{spectrum}, \atp{reserve}\\
\va{338}{S08}&A neutral reading of invariant multiplicities&\va{337}{337--365}&\atp{rep}\\
\va{367}{S09}&Vacuum comparison at one coupling&\va{366}{366--419}&\atp{flat}\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{Volume 14\quad Gravitational Dynamics and Constraint Closure}
\begingroup\smalltab
\begin{tabularx}{\linewidth}{@{}lYl@{}}
\toprule
\textbf{S10}&\textbf{Selected entry points in the argument}&\textbf{Here}\\\midrule
Waves&\vb{5}{Shape model}, \vb{801}{flavor response}, \vb{870}{retarded work}, \vb{880}{static work}&\atp{shape}--\pageref*{p-held}\\
Sources&\vb{979}{Wave stress}, \vb{1016}{cubic term}, \vb{1141}{free packets}, \vb{1306}{mixed action}&\atp{stress}--\pageref*{p-metric}\\
Reconstruction&\vb{1352}{Simplex}, \vb{1356}{two streams}, \vb{1363}{transport}, \vb{1369}{generator}&\atp{simplex}--\pageref*{p-inverse}\\
Operators&\vb{1387}{Expansion}, \vb{1455}{filtered test}, \vb{1471}{elimination}, \vb{1474}{loop reading}&\atp{bracket}--\pageref*{p-loop}\\
Locality&\vb{1479}{First moment}, \vb{1482}{local bound}, \vb{1491}{charged line}, \vb{1493}{next test}&\atp{locality}--\pageref*{p-line}\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{Which calculations can be checked from the text?}
For S01 P111 the original root-isolation centers enter the certificate. S02 P57 uses two integer matrices. The separate correlation test P60 also uses a four-label reference matrix. These inputs are needed to repeat the original verifications. See \ov{51}--\ov{53}, \va{423}{Vol.~13, p.~423}, \va{430}{p.~430} and \gd{32}. The numerical claims that use them are reported with that dependence.

The attaining matrix and decision rule on \atp{streams} extend \vb{1356}{P703}. The norm estimate on \atp{space} and Corollary B on \atp{weak} use \vb{1480}{P782} and the proof of \vb{1481}{P783}. Neither deduction depends on the numerical certificates.

\foot{\textbf{Offline coordinates}\enspace In the 12,363-page combined w002 PDF, add 10,054 to the page of Volume 13 or 10,524 to that of Volume 14. For example, \vb{1482}{V14.1482} is page 12,006. The \href{\ed/index.html}{searchable index} can locate a proposition by its study and number.}

\head{reading}{Relation to earlier work and references}{31\quad LITERATURE AND PROVENANCE}
Instruments \cite{DaviesLewis} specify the outcome and the state left behind. Quantum networks and multitime processes \cite{Chiribella,Pollock} describe the effect of an intervening operation. Here we also ask how a physical clock and memory implement that operation.

Soft spin-two emission constrains universal coupling under Lorentz invariance and pole assumptions \cite{Weinberg}. Other approaches start with spin-two self-interaction \cite{Deser} or hypersurface deformations \cite{HKT}. Our models first require a test of which sources and generators act on the same states.

The Hamiltonian lattice framework \cite{KogutSusskind} preserves the internal Gauss law on \atp{eliminate}. Whether spacetime deformations survive discretization is a separate question, also studied in Regge calculus \cite{BahrDittrich}. Our bound concerns two specific commutators.

\sub{References}
\begingroup
\linespread{1.04}\fontsize{10.25}{12.4}\selectfont
\renewcommand{\section}[2]{}

\endgroup
\foot{\textbf{Preparation and scope}\enspace OpenAI ChatGPT was used extensively in drafting and revision, developing and checking the deductions, locating references and preparing figures and \LaTeX{} source. The cited results retain their original assumptions. The external certificates described on \atp{atlas} have not been independently verified here.}
\label{lastpage}
\end{document}